\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Split-State Non-Malleable Codes with Quantum Shares at Asymptotic Rate One from Plain LWE},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}

\newcommand{\bits}{\{0,1\}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Dset}{\mathcal D}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\quadform}[2]{\langle #1\mid #2\mid #1\rangle}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\tn}[1]{\left\lVert #1\right\rVert_1}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\ind}[1]{\mathbf{1}\{#1\}}
\newcommand{\DT}{\widetilde D}
\newcommand{\KT}{\widetilde K}
\newcommand{\gT}{\widetilde g}
\newcommand{\reject}{\perp}
\newcommand{\same}{\star}
\newcommand{\negl}{\operatorname{negl}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\pref}{pref}
\DeclareMathOperator{\Adv}{Adv}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\inv}{inv}

\title{Split-State Non-Malleable Codes with Quantum Shares\\
at Asymptotic Rate One from Plain LWE}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
Assuming the quantum hardness of plain decisional learning with errors
(LWE), we construct public split-state non-malleable codes for classical
and quantum messages. Both codes achieve perfect recovery with two
equal-length quantum shares. The ratio of the message length to the
total share length tends to one. The constructions require no setup,
common reference string, or random oracle.

We prove one-shot computational non-malleability against two efficient,
noncommunicating parties with prior entanglement. For each strategy, an
efficient simulator chooses between identity and replacement (including
rejection) without access to the message or its reference. The same
simulator works for all efficient sources and observers of the decoded
output and the reference. For classical messages, statistical privacy
of either share holds unconditionally, even given both original headers.
For quantum messages, individual privacy is computational.

Decoding requires both returned payloads, whereas the two-source
non-malleable extractor we use allows the test to retain only one
party's private output. We first sum over returned labels to bound a
second moment of the range check. Spectral filtering then lets us fix
a shared state before sampling either header and place the joint
decoding test on one side of the extractor experiment, even when both
headers and both payloads change simultaneously.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

How much redundancy does a split-state non-malleable code need if each
share must also hide the message? In the split-state model, two
laboratories each receive one share of an encoding. They may share
entanglement in advance and act on their entire shares, but cannot
communicate once they receive them. Informally, a simulator should be
able to reproduce the effect of tampering on the decoded message by
either returning the message or replacing it. Both the choice and the
replacement must be independent of the input.

Even in the absence of tampering, the answer depends on whether the
shares are classical or quantum. For a uniform classical message $M$
of $s$ bits, any two classical shares $A_1,A_2$ that allow exact
recovery and individually reveal $o(s)$ bits of information satisfy
\[
  s-o(s)=I(M:A_2\mid A_1)\le H(A_2)\le\log|A_2|.
\]
The same bound holds for $A_1$, so the asymptotic aggregate rate is at
most one half. For a quantum share, the upper bound on the conditional
mutual information is $2\log|A_2|$, leaving room for rate one.
Gottesman's example \cite[Section~IV]{Gottesman} attains this rate for
privacy and recovery alone. The four Bell states encode two classical
bits in two qubits, each of which is maximally mixed.

A local Pauli operation, however, shifts the Bell label by an offset
of the laboratory's choice. We show that under plain LWE one can retain
asymptotic rate one and statistical privacy while achieving one-shot
computational non-malleability. Our construction protects a randomized
Bell label against additive offsets. The main challenge is to handle
general local quantum operations, which can also change the public
data used for decoding.

\subsection{The one-shot experiment}\label{sec:model}

All logarithms are binary. For a register $C$, write $|C|$ for its dimension.
Write $U_s$ for the uniform classical state on $s$ bits. The trace distance
of states is $\tfrac12\tn{\rho-\sigma}$, where $\tn{\cdot}$ is the trace
norm. The norm without a subscript is the vector norm or the induced
operator norm. We include all branch probabilities in subnormalized states.
A function is negligible in the security parameter $\lambda$ if its
absolute value is eventually below $\lambda^{-c}$ for every constant
$c>0$.

Both encoding and decoding are public. The aggregate rate of a code for
$s$ bits or qubits with share lengths $l_1,l_2$ is $s/(l_1+l_2)$.
A classical bit costs one qubit. We charge both headers, the coherent
ancilla and all padding. There is no initial shared resource for the honest
parties. In particular, there is no common reference string (CRS) or
secret verification key. We make no classical or quantum random-oracle
queries and need no quantum random oracle model (QROM).

\begin{definition}[Spatial tampering and simulation]\label{def:game}
A source prepares $\rho_{MR}$. For classical messages this means
$\sum_x p_x\ket{x}\bra{x}_M\otimes\rho_R^x$. The register $R$ is an
external reference. The encoder acts on $M$ with fresh private randomness
and sends one share to each laboratory. The laboratories start with a
joint state on a tensor product of two private spaces, independent of
$MR$ and of the encoder's randomness. Each applies a local channel to its
share and its private system and returns a register of the prescribed
length. The decoder acts once on the returned pair. A binary observer sees
the decoded output, including a possible rejection symbol $\reject$, and
$R$. Private work is discarded.

For every efficient strategy, including its preparation circuit, there
must be an efficient simulator given the strategy description. Without
access to $MR$, it produces an identity instruction or a replacement
output, which may be $\reject$. Thus the ideal output on the message
space extended by an orthogonal rejection symbol, together with $R$, is
\begin{equation}\label{eq:ideal}
    p\,\rho_{MR}+\sigma\otimes\rho_R,\qquad
    0\le p\le 1,\quad \sigma\ge 0,\quad \Tr\sigma=1-p .
\end{equation}
The first term uses the success embedding. A quantum replacement may be
a mixed state. The same simulator, hence the same $p$ and $\sigma$ at
each length, must work for all efficient sources and observers. Their
real and ideal acceptance probabilities must differ negligibly.
\end{definition}

Efficiency means uniformly generated polynomial-size quantum circuits,
including preparation of the initial entanglement. There is no further
restriction on its form, the local channels, or the support of the
returned labels. The argument also works throughout with nonuniform
polynomial-size circuits under the corresponding nonuniform assumption.
In both models the reductions use circuit descriptions, including the
preparation circuit for the shared state. They can purify each channel
and implement adjoints and controlled versions of the resulting circuits.
We allow exact Hadamard, Pauli and reversible Boolean gates, which suffice
for the honest algorithms with computational-basis measurements. We take
controlled gates and inverses to be available exactly in the reductions.
If they are synthesized instead, we choose precision so that the total
additional error in each reduction is negligible.

\begin{definition}[Individual privacy]\label{def:privacy}
For each complete share $C$ there is a state $\omega_C$, independent
of the source, such that the honest marginal on $CR$ is compared with
$\omega_C\otimes\rho_R$. Statistical privacy bounds their trace distance
by a negligible function for every allowed input state with no efficiency
restriction. Computational privacy requires indistinguishability for
efficient preparations and tests. We call the statistical guarantee
everlasting because the holder of a share may store and process it
without any time bound.
\end{definition}

\begin{theorem}[Classical messages]\label{thm:main}
Under Assumption~\ref{ass:lwe}, there is a public, setup-free two-split-state
code for classical strings with equal-length quantum shares, perfect
recovery, and aggregate rate tending to one. It satisfies
Definition~\ref{def:game} and has everlasting individual statistical privacy.
The latter conclusion holds unconditionally even if the observer is
given both original classical headers along with either quantum payload
side, including the left ancilla on that side.
\end{theorem}

\begin{corollary}[Quantum messages]\label{cor:quantum}
With the same assumption and share lengths, a public code for quantum
messages achieves perfect recovery including entanglement with $R$,
aggregate rate tending to one, computational non-malleability in
Definition~\ref{def:game}, and computational individual privacy.
\end{corollary}

Both constructions use the growing polynomial block lengths below.
For the header parameters $N,b$ of Section~\ref{sec:headers}, let $a$
be the smallest power of two at least $N$. Each share has $a^2+a+N+b$
qubits. The classical message has $2a^2$ bits, and the quantum message
has $2a^2+2a-2\lambda$ qubits. Thus both rates have loss $O(1/a)$.
The security of decoded outputs is computational in both cases.
The observer does not receive the laboratories' final memories.
Section~\ref{sec:limits} explains the effect of changing the privacy
or observation requirement.

\subsection{Technical overview}\label{sec:strategy}

In both codes, the public headers $t,d$ determine a short seed
$w=F_t(d)$, which a public generator expands into a pseudorandom
stream. For classical messages the stream masks a randomized
Bell label. For quantum messages it supplies the randomness for
encryption and authentication. In either case, an isometry $J$ applies
a Pauli to the right payload under the control of a register in uniform
superposition on the left. The decoder measures the returned headers
$i,j$ and checks membership in the range of the isometry. On success
it derives the stream for inner decoding from $F_i(j)$.

\paragraph{Replacing the stream.}
Replacing only the encoder's stream by uniform bits could prevent
recovery even without tampering. In our first hybrid, we sample $w$
uniformly and independently of $t,d$. For inner decoding the hybrid
reuses the encryption stream precisely when the physical headers
return unchanged, $(i,j)=(t,d)$. For every changed pair it
recomputes the stream publicly from $F_i(j)$, even if the changed pair
yields the original seed. A second hybrid replaces the encryption
stream and its reuse by a single uniform string. We call the comparison
between the real experiment and this second hybrid the
\emph{unrestricted replacement comparison}.
Both headers and both payloads may change simultaneously, with no
restriction on the support of the returned labels. Only the hybrids
need access to the original headers for decoding. Section~\ref{sec:cubic}
shows why the choice of header function matters for this comparison.

\paragraph{From a joint test to a one-sided test.}
The first hybrid poses the main difficulty. In an experiment with
local instruments, two-source non-malleable extraction lets us hide
the original seed given the recomputed seed and one laboratory's
private output. The decoder, however, needs \emph{both} payloads.
Squaring the full distinguishing score while retaining the recomputed
seed groups amplitudes according to that seed. The resulting expression
no longer separates the left labels from the right operation.

We therefore analyze the range check in isolation. By summing over
the returned right label before taking the second moment, we can
apply a Gram bound to a function of the right header alone. If
$K$ denotes the average range effect for an independent right header,
we insert the spectral filter $P_m=I-(I-K)^m$ on both sides of the
full test.

Expanding the filter gives products of range maps in which the Paulis
appear in conjugation averages. We use generator security to replace
one such average at a time inside a scalar expectation. The resulting
expression factors through a shared state fixed before either header
is sampled. In this auxiliary experiment the left laboratory holds
both payload registers needed for the test and the reference. We can
now apply the one-sided extractor bound to the subnormalized state on
joint success, retaining the actual recomputed seed on every changed
return. The range estimate and the filtered score for the identity
observable together bound the cost of removing the filter. We choose
its length separately for each target exponent without changing the
encoder, decoder or simulator.

\paragraph{Simulation.}
With a uniform stream, the simulator can sample the outcome on changed
headers without knowing the message. It remains to handle exact header
returns that pass the range check. For classical messages, a change in
the measured Bell label induces an additive displacement independent
of the message and the coin used to randomize the label. We include
a tag that detects any such nonzero displacement except with negligible
probability. For quantum messages, averaging over the Pauli mask gives
a subnormalized mixture of Pauli errors. A Bell measurement lets the
simulator sample the identity weight of this mixture.

\subsection{Prior work and scope}\label{sec:related}

Dziembowski, Pietrzak and Wichs introduced non-malleable codes
\cite{DPW}. Cheraghchi and Guruswami studied their information-theoretic
capacity \cite{CG}. In the classical split-state model, Aggarwal and
Obremski achieved constant rate \cite{AO20}, and Aggarwal, Kanukurthi,
Obbattu, Obremski and Sekar subsequently achieved rate one third
\cite{AKOOS22}. For computational security, Aggarwal, Agrawal, Gupta,
Maji, Pandey and Prabhakaran had already obtained asymptotic rate one
for two classical states using a compiler based on one-way functions
and augmented non-malleability \cite{AAGMPP16}. Here we ask whether
quantum shares allow us to attain this rate against entangled local
tampering while keeping each complete share statistically private for
classical messages.

The achievable rate depends on the tampering family. Ball and coauthors
studied circuits of bounded depth and fan-in \cite{BDKM16}, average-case
hardness for small-depth circuits, decision trees and streaming tampering
\cite{BDKM18}, and bounded polynomial-time tampering \cite{BDKLM19}.
Chattopadhyay and Li treated small-depth circuits and affine functions
\cite{CL17}. Gupta, Maji and Wang gave explicit rate-one codes for local
tampering \cite{GMW19}. In our model, locality refers to the separation
between the two laboratories. Each may act jointly on all its wires,
and the code is independent of the polynomial bounding any particular
strategy.

Aggarwal, Boddu and Jain studied classical split states under local
quantum tampering with shared entanglement \cite{ABJ24}. Batra, Boddu
and Jain obtained rate $1/2$ for encoding randomness and a two-split
code approaching rate $1/5$ for uniform classical messages \cite{BBJ25}.
For \emph{every prescribed} classical message, Boddu's preprint
\cite[Theorem~1 and Corollary~24]{Boddu26} gives statistical simulation
of the decoded output under arbitrary prior entanglement, with one
simulator per strategy. The aggregate rate approaches $1/5$ with unequal
classical shares and $1/8$ after balancing. Boddu, Goyal, Jain and
Ribeiro treated non-malleable codes and secret sharing for quantum
messages with an external reference \cite{BGJR24}. Our simulation
guarantee for the decoded output is computational, with one simulator
per efficient strategy for all efficient sources and observers. Our
rate accounts for two equal-length quantum shares, including both
headers and all padding.

For quantum messages, we compare only the single-use guarantees of
our companion paper \cite[Results A and B]{PWcontinuous}.
In the notation of that paper, Result~A requires no setup. For
$k=\lambda(2L+2\lambda)$ message qubits, one side
holds $L$ classical bits and the other holds $L$ classical bits and
$k+2\lambda$ qubits. The rate is $\lambda/(\lambda+1)$, but padding
the shorter share to match the longer one gives a rate of
$k/[2(L+k+2\lambda)]\to 1/2$. In Result~B each share consists of
$b$ qubits and $H$ classical bits. That construction achieves asymptotic
rate one with a fresh public CRS. Here we achieve the same limiting
rate with equal shares and no setup. Our capacity results \cite{PWcapacity}
cover statistical security for different share allocations, including
the case of commuting-operator tampering. Our near-half-rate construction
\cite{PWclassical} uses two classical shares and gives statistical
simulation against entangled or commuting operations.

The Pauli isometry in \eqref{eq:range} specializes the encryption
construction of Gunn, Ju, Ma and Zhandry \cite{GJMZ}. The companion
\cite{PWcontinuous} also uses this specialization, Gram operators on
prepared vectors, complement blocks of unit normalization and spectral
regularization. Two steps are specific to our comparison. We sum over
$j$ in the range moment \eqref{eq:twirlsquare} before applying the
Gram bound \eqref{eq:gram}. For the full score we use the
average $C$ in \eqref{eq:mixed} to fix the shared vector before sampling
either header. This places the quantum test on one side in
\eqref{eq:local} while retaining the actual recomputed seed $F_i(j)$.
The filtered identity score then contributes to the conditional error
bound in \eqref{eq:residual}--\eqref{eq:comparison}. We prove these
estimates and the classical privacy bound directly.

The only computational hypothesis is stated in Section~\ref{sec:lwe}.
The construction uses the two-source theorem of Boddu, Jain and
Kapshikar in its September 2024 formulation \cite{BJK} and a classical
character-sum bound \cite{LN}. Winter's continuity bound \cite{Winter}
enters only the privacy converse. The companion papers and the other
coding results above serve as comparisons. No proof depends on a
2025 or 2026 preprint.

\section{Plain LWE and a public generator}\label{sec:lwe}

The length of the generator seed determines how many bits we must
extract from the two headers. We therefore specify the LWE distribution
and the number of classical samples in the assumption, then account
separately for the random bits needed to sample the errors. Regev
\cite{Regev} gives background on learning with errors.

\begin{assumption}[Plain decisional LWE]\label{ass:lwe}
For $\lambda\ge 2$ let $u=4\lambda$, $a_0=8\lceil\log\lambda\rceil$ and
$q=2^{a_0}$. Draw $A$ uniformly in $\mathbb Z_q^{u\times\lambda}$ and
$s$ uniformly in $\mathbb Z_q^\lambda$, independently. Each coordinate
of $e\in\mathbb Z^u$ independently takes value $j$ with probability
\[
  \frac{\exp(-\pi j^2/\lambda^2)}
       {\sum_{i\in\mathbb Z}\exp(-\pi i^2/\lambda^2)} .
\]
The classical distributions $(A,As+e\bmod q)$ and $(A,v)$ for an
independent uniform $v\in\mathbb Z_q^u$ are indistinguishable to quantum
polynomial-time tests.
\end{assumption}

\begin{lemma}[Generator and seed budget]\label{lem:generator}
Set $C=2\lambda^2+1$ and
\[
 h=\lceil\log(C^u)\rceil+2\lambda,\qquad
 \ell=(u\lambda+\lambda)a_0+h .
\]
Under Assumption~\ref{ass:lwe} there is a deterministic public generator
$G$ on $\ell$ seed bits with any prescribed polynomial output length.
Its output on a uniform seed is computationally indistinguishable from
uniform. Its circuits can also be evaluated reversibly.
\end{lemma}

\begin{proof}
Truncate one error to $[-\lambda^2,\lambda^2]$ and renormalize.
For $j=\lambda^2+r$ with $r>0$ its unnormalized weight is at most
$\exp(-\pi\lambda^2-2\pi r)$. The normalizer is at least one. The total
tail cost over all samples is therefore $O(u\exp(-\pi\lambda^2))$.

Approximate the truncated coordinate law by dyadic masses within total
variation $2^{-3\lambda}/u$. For example, take
$B=5\lambda+\lceil\log(uC)\rceil+3$ and approximate each weight by a
nonnegative multiple of $2^{-B}$ within $2^{-B}$, keeping the central
weight exactly one. The sum of absolute errors is at most $C2^{-B}$.
Normalization costs at most twice this in $\ell_1$ norm. Round the
normalized masses down on the same grid and distribute the remaining
units to distinct entries. This adds at most $2C2^{-B}$ in $\ell_1$
norm. Range reduction and truncated power series give the required
absolute precision in polynomial time. Approximating to a few guard
bits suffices since either nearby grid point within the target error
is allowed.

Use just $h$ random bits for the \emph{whole} product law. Regard them as
a point in $\{0,2^{-h},\ldots,1-2^{-h}\}$. Partition $[0,1)$ into
half-open intervals in lexicographic word order, with lengths equal to
the product probabilities. At each step subdivide just the selected
prefix interval into $C$ children. The endpoints have at most $uB$
fractional bits. Each final interval has probability error at most
$2^{-h}$ under the grid, so the total variation cost is at most
$C^u2^{-h}\le 2^{-2\lambda}$. Write $e(z)$ for the vector thus sampled.

The map
\[
 (A,s,z)\longmapsto (A,As+e(z)\bmod q)
\]
takes $\ell$ uniform bits and gains $(u-\lambda)a_0-h$ bits. This is
positive for all sufficiently large $\lambda$ since
$h=8\lambda\log\lambda+O(\lambda)$ and
$(u-\lambda)a_0\ge 24\lambda\log\lambda$. The uniform comparison law
is exactly uniform in binary because $q$ is a power of two. The sampling
errors just proved sum to a negligible function. The assumption gives
security for one step.

Retain the first $\ell$ output bits as the next seed, emit the rest,
and iterate until enough bits have been emitted. Truncate the last
block. In hybrids that replace successive steps from the beginning by
fresh uniform outputs, the next seed is uniform and independent of all
previous releases. A uniformly chosen step, with the earlier releases
sampled independently and all later steps computed publicly, telescopes
the signed acceptance differences. One can pad the step count to a
power of two using zero differences. This costs only a polynomial
factor. Reversible evaluation follows by retaining and then uncomputing
the work bits of the classical circuits.
\end{proof}

We write $G_r(s)$ for the first $r$ output bits and abbreviate this
to $G(s)$ when the length is clear. The generator advantage $\Adv$
of a binary test is the absolute difference between its acceptance
probabilities on a generator output and on a uniform string. Each
reduction below receives a single \emph{classical} challenge string.
The reduction evaluates $G$ itself everywhere else, including under
coherent control. Thus we need no assumption about related seeds.
As usual, the code families are specified for sufficiently large
parameters. The finitely many shorter lengths may use the first
admissible block size.

\section{Public headers}\label{sec:headers}

The headers serve two purposes in the proof. First, given the left
header and the seed, the reduction must be able to sample the right
header exactly from its conditional distribution. The reduction uses
this sampler to evaluate signed expectations efficiently. Second, we
need to hide the original seed even when the test has access to the
seed recomputed from changed headers. We will use this guarantee once
we have placed the quantum part of the test on one side.

\subsection{The two-source input}\label{sec:extractor}

For a normalized state $\rho_{XZ}$, the inequality
$H_{\min}(X\mid Z)_\rho\ge k$ means that
$\rho_{XZ}\le 2^{-k}I_X\otimes\tau_Z$ for some density matrix $\tau_Z$.
A subnormalized upper witness of trace at most one suffices since it
can be enlarged. A classical register with a coherent copy has matching
basis labels in a purification, so tracing its copy dephases that
register.

\begin{theorem}[Two-source extraction, Boddu--Jain--Kapshikar]\label{thm:bjk}
Use the full version of \cite{BJK}, Definitions~16--18, Theorem~3,
and Algorithm~4 with Theorem~7. For the lengths specified below there
is an efficient deterministic function
$\Ext$ on two $N$-bit sources with $N/4$ output bits, allowing an
entropy deficit $\kappa$ of order $N^{1/4}$ and trace-norm error
$\eta\le 2^{-N^{c_*}}$ for some constant $c_*>0$. The following is the
direction we use.

Let a pure state have sources $X,Y$, coherent copies $\widehat X,\widehat Y$
and private systems $E_X,E_Y$ satisfying
\[
 \begin{aligned}
 H_{\min}(X\mid Y\widehat Y E_Y)&\ge N-\kappa,\\
 H_{\min}(Y\mid X\widehat X E_X)&\ge N-\kappa.
 \end{aligned}
\]
Local isometries on $X E_X$ and $Y E_Y$ preserve the sources and form
classical outputs $X',Y'$ with coherent copies and private work
$E_X',E_Y'$. Suppose $\Pr[X'\ne X]=1$ or $\Pr[Y'\ne Y]=1$.
For $Z=\Ext(X,Y)$ and $Z'=\Ext(X',Y')$,
\[
 \tn{\rho_{ZZ'YY'E_Y'}-U_{N/4}\otimes\rho_{Z'YY'E_Y'}}\le\eta .
\]
\end{theorem}

We place $X$ on the \emph{right} and $Y$ on the \emph{left}. The private
systems $E_X,E_Y$ correspond to $N,M$ in \cite{BJK}. Definition~18
there uses the full trace norm and the actual marginal on $Z'YY'E_Y'$.
Thus no factor of two or change of marginal is needed. Truncating both
outputs to $2b$ bits and discarding any left work preserves the bound.
The input may be a projected pure state satisfying both entropy bounds.
On each application one fixed side must change with certainty, and only
the left private output is exposed.

\paragraph{Uniform choice of lengths.}
Take $b$ to be the smallest power of two at least $8\ell$ and set
$H=2^b$, $L=2^\ell$. We choose the free deficit parameter of
\cite[Section~5]{BJK} explicitly. The upper bound $O(N^{1/4})$ in
their Theorem~3 alone would not give the lower bound we need.
Subscripts $\mathrm B$ denote their internal parameters. Fix sufficiently
large integers $J_0\ge 2$ and $c_{\mathrm B}$ independent of $\lambda$.
Set
\[
 N=b^{8J_0},\qquad
 \kappa=k_{\mathrm B}=\frac{5b^{2J_0}}{2^{c_{\mathrm B}}},\qquad
 v_{\mathrm B}=q_{\mathrm B}=2^{b^2},\qquad
 \epsilon_{\mathrm B}=N/v_{\mathrm B}.
\]
Here $J_0$ makes $1/(4J_0)$ sufficiently small for the error exponent
in their Section~5 and $c_{\mathrm B}$ fixes a small constant multiple of
$N^{1/4}$. Eventually $k_{\mathrm B}$ is integral,
$q_{\mathrm B}\le 1/\epsilon_{\mathrm B}^2$ and the full-norm error
$\eta=O(\epsilon_{\mathrm B})$ is at most $2^{-10b}$ since
$\log N=8J_0\log b$. In particular one may take $c_*=1/(8J_0)$.
Both codes thus use the same polynomial length with
\[
        N/4\ge 2b,\qquad \kappa\ge 10b,\qquad
        \eta\le 2^{-10b},\qquad N\ge 10b .
\]

The first inner product has $3k_{\mathrm B}/b^2$ field coordinates,
an integer for large $b$. For the advice code, use the evaluations at
all $v_{\mathrm B}$ field points of a polynomial over $\F_{q_{\mathrm B}}$
of degree below $N$. Embed the source bits as its $N$ coefficients.
The field code has rate $N/v_{\mathrm B}$ and distinct words agree
on at most $(N-1)/v_{\mathrm B}$ of the points. The $b^2$-bit index
specifies one point. Horner evaluation computes just that symbol in
$O(N)$ field operations.

Set $\epsilon'_{\mathrm B}=\epsilon_{\mathrm B}^2 2^{-C_1 k_{\mathrm B}}$.
Take $s_{\mathrm B}=b_{\mathrm B}$ to be the least power of two at least
$C_2 k_{\mathrm B}^2\log N$, and $h_{\mathrm B}=10s_{\mathrm B}$.
Choose the fixed constants $C_1,C_2$ sufficiently large in that order.
The advice length $a_{\mathrm B}=6k_{\mathrm B}+2b^2$ is $O(k_{\mathrm B})$,
so $C_1$ absorbs the $2^{O(a_{\mathrm B})}$ loss on
$\sqrt{\epsilon'_{\mathrm B}}$. These seed lengths cover the
$O(\log^2(N/\epsilon'_{\mathrm B})\log N)$ requirement by ignoring
unused seed bits. We have $a_{\mathrm B}h_{\mathrm B}=o(N)$ and
$h_{\mathrm B}=o(k_{\mathrm B}^3)$. Since $k_{\mathrm B}$ is five times
a power of two, $h_{\mathrm B}$ divides $3k_{\mathrm B}^3$ eventually.
Thus the second inner product also has an integral block count.

\paragraph{Conditioning convention.}
In \cite[Protocol~10]{BJK}, Alice holds $X$ and Bob holds $Y$.
Immediately before Bob sends $Y_2$, the prose on p.~36 of version~5
interchanges the conditioning labels. Their Lemma~2 bounds the loss
against the \emph{opposite} laboratory, as in the protocol. At most
$6k_{\mathrm B}+2\log q_{\mathrm B}\le 7k_{\mathrm B}$ bits have crossed
in either direction. Thus $X$ given Bob and $Y$ given Alice each have
min-entropy at least $N-8k_{\mathrm B}$. Each second prefix has at
least $3k_{\mathrm B}^3-8k_{\mathrm B}\ge 2k_{\mathrm B}^3$ bits of
conditional min-entropy. The first prefixes have at least $2k_{\mathrm B}$
bits each before communication. For the two applications of their
Claim~5 at error $\epsilon_{\mathrm B}^2$, the respective surpluses
over the prefix length in the sum of the two entropy bounds are at
least $k_{\mathrm B}$ and $k_{\mathrm B}^3$. These exceed the respective
output lengths $b^2$ and $h_{\mathrm B}$ by more than
$4+16\log(1/\epsilon_{\mathrm B})$ for large $b$.

\paragraph{Field representations.}
We fix a binary basis for $\F_H$. Outside the cited extractor all binary
extension degrees used for the code are powers of two. To implement them,
start with $\F_2$ and double the degree at each step. Test basis
elements to find one, say $v$, of absolute trace one. The trace is a
nonzero linear functional, since its defining polynomial is nonzero of
degree smaller than the field size. The image of $x\mapsto x^2+x$ is
the trace-zero space by its kernel size and trace invariance. Thus
$Z^2+Z+v$ is irreducible. The tower gives a basis and field
arithmetic in polynomial time, including inversion by exponentiation.
The extractor field of degree $b^2$ uses the same tower. For degree
$h_{\mathrm B}$ start with a fixed irreducible binary polynomial of
degree five and then double. All lengths and bases are therefore
uniformly computable in polynomial time. We use the same deterministic
extractor circuit in classical and reversible evaluations.

\subsection{An exactly balanced seed}\label{sec:sampler}

Draw $t,x$ independently and uniformly in $\bits^N$ and draw $r$
uniformly in $\F_H$, independently. The left header is $t$ and the
right header is $d=(x,r)\in\Dset=\bits^N\times\F_H$. Read the first
$2b$ bits of $\Ext(x,t)$ as two field elements $(a_{\mathrm{aff}},c_0)$. Define
\begin{equation}\label{eq:header}
   a_{\mathrm{aff}}^*=\begin{cases}
     a_{\mathrm{aff}} & a_{\mathrm{aff}}\ne 0,\\
     1 & a_{\mathrm{aff}}=0,
   \end{cases}
   \qquad F_t(d)=\pref_\ell(a_{\mathrm{aff}}^*r+c_0).
\end{equation}
Here $\pref_\ell$ takes the first $\ell$ coordinates in the fixed
binary basis. Apply the same rule to every returned pair $(i,j)$,
where $i$ is the left header and $j=(x',r')$ is the right header. Define
\[
 v(t,i,d,j)=
 \begin{cases}
   \same & (i,j)=(t,d),\\
   F_i(j) & (i,j)\ne(t,d).
 \end{cases}
\]
The marker $\same$ is outside the seed alphabet. In particular, changing
only $r$ gives a recomputed seed.

\begin{lemma}[Exact fibers]\label{lem:fiber}
Given any $t,x$, the seed $F_t(x,r)$ is uniform for uniform $r$.
To sample $d$ given $t,F_t(d)=w$, choose $x$ uniformly, choose $z$
uniformly among the field elements with prefix $w$, and return
$(x,(z-c_0)/a_{\mathrm{aff}}^*)$.
\end{lemma}
\begin{proof}
For every $x,t$ the affine map on $r$ is a permutation. Each prefix
has exactly $H/L$ preimages. Consequently conditioning on the prefix
leaves $x$ uniform, and inverting on a uniform completion is exact.
\end{proof}

The correction at $a_{\mathrm{aff}}=0$ ensures exact sampling at every base pair.
We will pay a statistical error for it only when two distinct field
arguments are evaluated at the same base pair.

\subsection{Joint local successes with left residual work}\label{sec:flags}

The range check will lead to an experiment in which each laboratory
reports a local success flag. In addition to the left laboratory's
residual state, the test receives the marker on an exact return and
the recomputed seed otherwise. We bound the distance on the
subnormalized state so that the error does not depend on how rarely
the two laboratories succeed together.

\begin{lemma}[Returned seed]\label{lem:flags}
Let two laboratories share any finite-dimensional state independent of
$t,d$. Each applies a local trace-nonincreasing instrument to its header
and private space, with a success flag and a returned label $i$ or $j$
on success. Neither is given $W=F_t(d)$. On joint success let
$V=v(t,i,d,j)$, keep any desired left residual $Q$ (possibly including
$t,i$), and discard the right residual. The resulting subnormalized
state satisfies
\begin{equation}\label{eq:flags}
 \tn{\rho_{WVQ}-U_\ell\otimes\rho_{VQ}}\le\delta,\qquad
 \delta=2\eta+8H\,2^{-\kappa}+2/H .
\end{equation}
The state and instruments may be chosen separately for each fixed
external parameter independent of the two headers.
\end{lemma}

\begin{proof}
Fix $r$. Purify the independent shared state, assigning any extra
purification to a laboratory. Prepare uniform $X=x$ and $Y=t$ with
local coherent copies. Implement the instruments coherently, controlled
on the intact sources, and retain their flags and copies of the computed
labels. Tracing out unused copies gives the original classical-quantum
experiment. Partition the joint successes by
\[
        \ind{i=t},\qquad \ind{x'=x},\qquad r'.
\]
Each of the at most $4H$ pieces is an intersection of two local
projections. The two equality tests require only a laboratory's own
source and output.

\paragraph{Entropy after the projections.}
Consider a piece of probability $p>0$. Normalize the projected pure
state and treat the already computed labels as private work. Both
min-entropies in Theorem~\ref{thm:bjk} are at least $N+\log p$.
To see this, condition on $X=x$ before the projections. The opposite
system $Y\widehat Y E_Y$ has the same density operator $\tau$ for each
$x$ because the operations on the right are trace preserving before
flag selection and cannot signal. Selecting the right flag gives a
substate bounded above by $\tau$ for every $x$. Compressing by the left
flag gives a common bound $\tau'$ of trace at most one. With the
uniform source weight and normalization the marginal is bounded by
\[
     \rho_{X Y\widehat Y E_Y}
          \ \le\ \frac{2^{-N}}{p}\,I_X\otimes\tau'.
\]
The unused copy of $X$ makes this marginal classical in $X$.
Reversing the two laboratories in the argument gives the second
inequality, with $Y$ classical. This is the local conditioning argument
of \cite[Lemma~5]{BJK} in the form needed here.

\paragraph{A changed base source.}
Suppose $p\ge 2^{-\kappa}$. If either base source changed, copy the
previously computed $x',i$ into the new outputs and their coherent copies
by local isometries. The fixed equality bits ensure the no-fixed-point
condition on one side throughout the piece. Theorem~\ref{thm:bjk}
makes $(a_{\mathrm{aff}},c_0)$ $\eta$-close in trace norm to fresh uniform given the
returned prefix and the left work. With $r,r'$ fixed, compute both
affine evaluations. In the product comparison $c_0$ is independently
uniform, hence the original seed is uniform given the actual $VQ$.
Contractivity gives normalized error at most $\eta$.

\paragraph{Two unchanged base sources.}
Use an auxiliary output $X'$ obtained by flipping the first bit of
$X$ and take $Y'=Y$. Discard the auxiliary extraction. This gives
$\eta$-closeness of $(a_{\mathrm{aff}},c_0)$ to uniform given the left work. If $r'=r$,
then $V=\same$. Otherwise, in the uniform model with uncorrected slope,
\[
     (a_{\mathrm{aff}},c_0)\longmapsto
     (a_{\mathrm{aff}}r+c_0,a_{\mathrm{aff}}r'+c_0)
\]
is a bijection of $\F_H^2$ because $r-r'\ne 0$. Correcting the slope
changes the pair with probability at most $1/H$, and each single
evaluation is still exactly uniform. Taking prefixes therefore gives
trace-norm error at most $2/H$ from the product of the two uniforms.
Let $\bar\rho$ denote the corrected uniform model on this normalized
piece. Passing from $\rho_{WVQ}$ to $\bar\rho_{WVQ}$ costs at most
$\eta$, and returning from $\bar\rho_{VQ}$ to the actual $\rho_{VQ}$
costs at most another $\eta$ by partial trace. The total cost is at
most $2\eta+2/H$, also valid for the marker case.

Finally multiply each normalized estimate by its piece probability.
For $p<2^{-\kappa}$ use the trivial trace-norm bound $2p$.
The sum of these small-piece costs is at most $8H\,2^{-\kappa}$.
Summing and averaging over $r$ proves \eqref{eq:flags}. No conditioning
loss depending on the actual joint success probability remains.
\end{proof}

\subsection{A second moment after summing out the labels}\label{sec:gram}

For the range check alone we can sum over the returned labels. The
remaining question is how much conditioning on a seed changes the
expectation of a function of the right header. For each $w\in\bits^\ell$
we introduce the centered function
\[
       h_{tw}(d)=L\ind{F_t(d)=w}-1 .
\]
By Lemma~\ref{lem:fiber}, $\E_d h_{tw}(d)=0$ and, for any function $f$,
\[
 \E_d h_{tw}(d)f(d)=\E_{d\mid t,w} f(d)-\E_d f(d).
\]
Here $d\mid t,w$ denotes the conditional law in the lemma. We can
sample $d$ exactly and efficiently both from this law and from the
uniform law on $\Dset$. The identity itself places no efficiency
requirement on $f$.

\begin{lemma}[Averaged Gram bound]\label{lem:gram}
For each $w$ and every Hilbert-space-valued function $f$ of the right
header alone,
\begin{equation}\label{eq:gram}
  \E_t\norm{\E_d h_{tw}(d) f(d)}^2
       \le \gamma\,\E_d\norm{f(d)}^2,\qquad
  \gamma=L^2\sqrt{\eta+2^{-N}} .
\end{equation}
Moreover, for independent uniform headers,
$\TV((F_t(d),d),U_\ell\otimes U_{N+b})\le\sqrt\gamma/2$.
\end{lemma}

\begin{proof}
Form the real kernel $\Gamma_{tu}=\E_d h_{tw}(d)h_{uw}(d)$. Fix a nonzero
$N$-bit shift $s$. Apply Theorem~\ref{thm:bjk} on independent uniform
sources to $X'=X$, $Y'=Y\oplus s$. It compares the first extractor
prefix to uniform given the second prefix and $t$, with error at most
$\eta$. For any fixed $r$, compute both seeds using \eqref{eq:header}.
In the comparison the first seed is independently uniform, so the
product of the two centered functions has mean zero conditional on $t$.
Its absolute value is bounded by $L^2$. Since $t$ is retained, the test
can take a different sign at each $t$. Averaging over $r$ gives
\[
       \E_t |\Gamma_{t,t\oplus s}|\le L^2\eta .
\]
Every entry has magnitude at most $L^2$. The zero shift has probability
$2^{-N}$, whence $\E_{t,u}|\Gamma_{tu}|^2\le L^4(\eta+2^{-N})$.

Equip the scalar function spaces with the uniform probability inner
products. The operator $\mathcal A_w f(t)=\E_d h_{tw}(d)f(d)$ satisfies
$(\mathcal A_w\mathcal A_w^\dagger g)(t)=\E_u \Gamma_{tu}g(u)$. Hence
\[
 \norm{\mathcal A_w}^2
   =\norm{\mathcal A_w\mathcal A_w^\dagger}
   \le \big(\E_{t,u}|\Gamma_{tu}|^2\big)^{1/2}\le\gamma
\]
by the Hilbert--Schmidt norm bound. Apply this to each coordinate and
sum the squared norms to get \eqref{eq:gram} with no dimension factor.
Applying the adjoint to the constant function one gives
$\E_d|\E_t h_{tw}(d)|^2\le\gamma$. Thus the total variation in the
statement is
$\tfrac12\E_{w,d}|\E_t h_{tw}(d)|\le\sqrt\gamma/2$.
\end{proof}

Lemma~\ref{lem:gram} allows vectors of arbitrary dimension provided
the function is independent of $t$. Lemma~\ref{lem:flags} allows the
recomputed value $F_i(j)$ to depend on both labels, but exposes the
private work of the left laboratory alone.

\section{The coherent range check and the comparison}\label{sec:range}

Both codes add a coherent register to the left share. Before inner
decoding, the decoder tests whether this register and both returned
payloads lie in the range of the encoding isometry.

\subsection{Public encoding and decoding}\label{sec:outer}

Let $A,B$ be $n$-qubit registers for a polynomially bounded $n$.
For $z=(p,q)\in\bits^{2n}$ use the real Paulis
$W_z=X^pZ^q$, so $W_z\ket{x}=(-1)^{q\cdot x}\ket{x\oplus p}$.
An $\ell$-qubit register $S$ controls the isometry
\begin{equation}\label{eq:range}
       J\xi=\frac{1}{\sqrt L}\sum_{s\in\bits^\ell}
              \ket{s}_S (I_A\otimes W_{G_{2n}(s)})\xi .
\end{equation}
This is the encryption-based commitment map of Gunn, Ju, Ma and
Zhandry \cite[Eq.~(1) and Theorem~5.3 of the preprint]{GJMZ} with
encryption unitaries $W_{G_{2n}(s)}$ on $B$ and identity on $A$.
We use the map without invoking its binding theorem.
Orthogonality of the seed register
gives $J^\dagger J=I$, even for a generator with collisions.
To check the range, undo the controlled Paulis, apply Hadamard gates
to $S$, and project onto $0^\ell$. The success map is $J^\dagger$
and the success effect is $JJ^\dagger$.

Sample the headers as in Section~\ref{sec:sampler}. Use the stream
$G(w)$ for $w=F_t(d)$ in an inner encoder producing $AB$, then apply
$J$. The two shares are
\[
\begin{array}{@{}lll@{}}
  \toprule
    & \text{Contents} & \text{Number of qubits}\\
  \midrule
  \text{Left}  & t,\ S,\ A,\ 0^{b-\ell} & N+\ell+n+(b-\ell)\\
  \text{Right} & d=(x,r),\ B & N+b+n\\
  \bottomrule
\end{array}
\]
The decoder ignores the padding and measures both headers in the
computational basis. On range failure it rejects. On success it invokes
the inner decoder with $G(F_i(j))$. Sections~\ref{sec:classical}
and~\ref{sec:quantum} specify the two inner codes. Until then the only
requirements are efficiency and dependence on the original headers
solely through the encryption stream, with analogous dependence on
the returned headers for decoding.

\subsection{Three laws for the stream}\label{sec:laws}

The following experiments all run the same local strategy, public $J$
and range check. In the last two experiments the comparison of physical
labels is available to the experimenter.
\begin{description}
\item[Real.] Use independent uniform $t,d$ and the stream $G(F_t(d))$.
Equivalently, take independent uniform $t,w$, then sample $d\mid t,w$.
\item[Independent seed.] Choose $t,d,w$ independently and uniformly.
Encrypt with $G(w)$. On $V=\same$ use that same stream for inner
decoding. On $V\ne\same$ use $G(V)$.
\item[Uniform stream.] In the independent-seed experiment replace
the encryption stream and its reuse on $\same$ by a single uniform
string of the requisite length. Keep $G(V)$ on every changed return.
\end{description}
In the conditional description of the real law, $F_t(d)=w$ identically,
so the independent experiment's decoding rule is also correct there.
The two laws differ only in the sampling of $d$. The conditional
sampler is for the reduction. Public encoding samples $t,d$ directly.

\begin{theorem}[Unrestricted replacement comparison]\label{thm:comparison}
Under Assumption~\ref{ass:lwe}, for any efficient source and spatial
strategy of Definition~\ref{def:game}, every efficient binary observer
of the decoded output and reference has negligible acceptance gap
between the real and uniform-stream experiments. Both returned headers
and both returned payloads may be changed simultaneously.
\end{theorem}

We express the first gap as a signed expectation in the rest of this
section and prove the theorem in Section~\ref{sec:transfer}.

\subsection{Subtracting rejection}\label{sec:score}

Range failure may be correlated with the reference. To account for
this correlation, we compare the actual decoder with one that always
rejects. For a fixed source, strategy and observer, $E_{\reject}$ denotes
the observer's effect on $R$ given an unconditional rejection. For
fixed $w,v$, the effect $E_{wv}$ on $ABR$ describes inner decoding
followed by the observer on range success.
The inner decoder uses $G(w)$ for $v=\same$ and $G(v)$ otherwise.
The resulting difference of effects is
\[
             T_{wv}=E_{wv}-I_{AB}\otimes E_{\reject}.
\]
Both effects lie between zero and the identity, so $T_{wv}$ is Hermitian
of norm at most one and acts trivially on private work. We subtract
$\Tr(E_{\reject}\rho_R)$ from both acceptance probabilities. This
quantity is common to the two experiments because discarding the
output of a trace-preserving channel leaves the reference marginal
unchanged. Indeed, range failure contributes the effect
$(I-JJ^\dagger)\otimes E_{\reject}$ and success contributes
$J E_{wv}J^\dagger$, with identities on $R$ implicit. After the
subtraction only $J T_{wv}J^\dagger$ remains.

\subsection{Blocks of the local channels}\label{sec:maps}

For fixed $w$, we write $\psi_w$ for a unit vector purifying the state
just before tampering, with the sampled headers omitted. It includes
the encrypted payload after the isometry, the reference, purifications
of private coins and the shared entanglement. The vector is independent
of $t,d$ once we fix $w$. We absorb the fixed input padding and the
discarded output padding into the left channel. The blocks of the two
isometric dilations corresponding to the returned labels are $A_{ti}$
and $B_{dj}$. In particular,
\[
       \sum_i A_{ti}^\dagger A_{ti}=I,\qquad
       \sum_j B_{dj}^\dagger B_{dj}=I .
\]
Measuring the classical input headers leaves their joint state
unchanged. The decoder's measurements justify selecting blocks on
output even if the laboratories return coherent superpositions of
headers.

With identities on untouched registers implicit, we write
\[
 \phi_{tiw}=A_{ti}\psi_w,\qquad
 D_{dj}=J^\dagger B_{dj},\qquad
 D_d=\sum_j\ket{j}\otimes D_{dj}.
\]
Thus $\sum_i\norm{\phi_{tiw}}^2=1$ and $D_d$ is a contraction.
It acts on the returned $SA$ and the initial right system, including
the right input payload. For fixed $t,i,w$, the test $T_d$ is block
diagonal in $j$ with blocks $T_{w,v(t,i,d,j)}$. We use the operators
\begin{equation}\label{eq:operators}
 \begin{aligned}
 K_d&=D_d^\dagger D_d,& K&=\E_d K_d,&
 K_c&=\E_{d\mid t,w}K_d,\\
 \mathcal O[T]&=\E_d h_{tw}(d)D_d^\dagger T_d D_d,
 &\mathcal O[I]&=K_c-K .
 \end{aligned}
\end{equation}
The conditional operator $K_c$ depends on $t,w$, and $\mathcal O[T]$
may also depend on $i$. The operator $K$ is independent of all three.
Using the two laws for the right header, we subtract the independent-seed
acceptance probability from the real one to obtain the signed gap
\begin{equation}\label{eq:score}
     g[T]=\E_{t,w}\sum_i\quadform{\phi_{tiw}}{\mathcal O[T]} .
\end{equation}
For $T=I$ the score measures only the gap in range success
probabilities. In this case the sum over the returned label $j$
already takes place inside $K_d$.

\section{Spectral filtering and pre-distributed transfer}\label{sec:transfer}

To prove Theorem~\ref{thm:comparison}, we will place both payloads on
the left in an auxiliary experiment whose shared state is independent
of the headers. A single range map exposes its coherent seed register.
In a product of a range map and an adjoint, the seed appears in a
Pauli conjugation average that we can simulate with a classical
generator challenge.

\subsection{A Pauli average inside a product}\label{sec:products}

We write $U$ for the initial right space including its payload, $E$
for the right private output, and $B_0$ for a copy of the returned
register $B$ of dimension $d_B=2^n$. The maximally entangled state
$\Phi=d_B^{-1/2}\sum_y\ket{y}_B\ket{y}_{B_0}$ defines the maps
\begin{equation}\label{eq:bellmap}
 \begin{aligned}
 V_{dj}&=(\bra{\Phi}_{BB_0}\otimes I_E)(B_{dj}\otimes I_{B_0}),\\
 \DT_{dj}&=I_{AB}\otimes V_{dj},\qquad
 \DT_d=\sum_j\ket{j}\otimes\DT_{dj}.
 \end{aligned}
\end{equation}
We leave tensor permutations implicit. Stacking $V_{dj}$ over $j$
gives a right isometry followed by a normalized Bell projection, hence
a contraction. It follows that $\DT_d$ is a contraction as well.
Table~\ref{tab:types} records the input and output registers of the
maps used in the argument.

\begin{table}[htbp]
\centering
\caption{Registers of the maps in the comparison. Juxtaposition denotes
a tensor product. We omit the left private work, reference and identity
factors common to a composition.}\label{tab:types}
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
Map & Input & Output & Map & Input & Output\\
\midrule
$B_{dj}$ & $U$ & $BE$ & $V_{dj}$ & $UB_0$ & $E$\\
$J^\dagger$ & $SAB$ & $AB$ & $\DT_{dj}$ & $ABUB_0$ & $ABE$\\
$D_{dj}$ & $SAU$ & $ABE$ & $C_d$ & $U$ & $BUB_0$\\
$Z$ & $SAU$ & $ABUB_0$ & $H_{\mathrm{right}}$ & $UB_0$ & $UB_0$\\
\bottomrule
\end{tabular}
\end{table}

For a second header $e$ and label $l$, contracting over the basis of
$B_0$ gives
\[
 V_{dj}V_{el}^\dagger
  = \frac{1}{d_B}\sum_y(\bra y_B\otimes I_E)
         B_{dj}B_{el}^\dagger(\ket y_B\otimes I_E)
  = \frac{\Tr_B(B_{dj}B_{el}^\dagger)}{d_B}.
\]
We can now compare this partial trace with the $(j,l)$ block of
$D_dD_e^\dagger$. The operator in the middle of that block is
\[
 \begin{aligned}
 J^\dagger(I_{SA}\otimes B_{dj}B_{el}^\dagger)J
   &= I_A\otimes
       \E_s W_{G_{2n}(s)}^\dagger(B_{dj}B_{el}^\dagger)W_{G_{2n}(s)} .
 \end{aligned}
\]
The Paulis act only on $B$. For any operator $M$ on $BE$, the
uniform Pauli average satisfies
\[
        \E_z W_z^\dagger M W_z
             = I_B\otimes\frac{\Tr_B M}{d_B}
        \qquad(z\text{ uniform in }\bits^{2n}).
\]
Indeed, $\Tr(W_z^\dagger W_v)=d_B\ind{z=v}$, since a nonzero shift
has zero diagonal and a nonconstant phase sums to zero. For $z=(p,q)$
and $v=(p',q')$ the relation $ZX=-XZ$ on one qubit gives
\[
      W_z^\dagger W_v W_z=(-1)^{p\cdot q'+q\cdot p'}W_v .
\]
For $v\ne0$ this sign is a nonconstant binary character of $z$, so
only the identity coefficient in the Pauli expansion survives the
average. Replacing the generator output by a uniform Pauli label in
the block above therefore gives precisely $\DT_{dj}\DT_{el}^\dagger$.

The same calculation applies when either header is in uniform
superposition. For this purpose we define
\[
 D=\frac1{\sqrt{|\Dset|}}\sum_d\ket d\otimes D_d,\qquad
 \DT=\frac1{\sqrt{|\Dset|}}\sum_d\ket d\otimes\DT_d .
\]
Then $K=D^\dagger D$, and $\KT=\DT^\dagger\DT$ is the identity on
$AB$ tensored with a positive contraction on $UB_0$. By linearity,
the averaging identity extends to $D_dD^\dagger$, $DD_e^\dagger$
and $DD^\dagger$. Within each occurrence of a product, all blocks
use the same Pauli label.

\subsection{Implementing the scalar substitutions}\label{sec:blocks}

Generator security applies to efficient binary tests. We show how to
implement such a test with a single challenge when one product in a
scalar expectation changes. The argument requires no operator-norm
bound on the difference of the products.

\paragraph{Contractions and complements.}
We represent each rectangular contraction used below as a block
$M=E_{\mathrm{out}}^\dagger U_0 E_{\mathrm{in}}$ of a unitary, with $E_{\mathrm{in}}$
and $E_{\mathrm{out}}$ the standard zero-ancilla embeddings. Dilations,
Hadamard preparation, and zero or Bell tests give circuits of this form
for $D_d,D,\DT_d,\DT$. In $D$ the header register remains available,
so the adjoint implements the normalized summation. We purify
measurements by retaining output copies and all work. Reversing the
unitary and exchanging the embeddings gives the adjoint block. For a
product, each factor uses fresh work registers and we defer all zero
tests until we take the final block. In particular,
\[
 I-MM^\dagger
    =E_{\mathrm{out}}^\dagger U_0
       (I-E_{\mathrm{in}}E_{\mathrm{in}}^\dagger)U_0^\dagger E_{\mathrm{out}}.
\]
A flag for the complement of the zero subspace implements the middle
projection. Thus each complement has unit normalization even when the
domains have different sizes. Powers of these complements retain the
same normalization.

\paragraph{Observable and state.}
Running the purified test circuit, projecting onto acceptance and
reversing the circuit gives a block for the test effect. We prepare
a fair control, apply the two effect blocks with opposite signs and
undo the control preparation to obtain $T_d/2$. The circuit computes
and uncomputes the marker and the replacement seed coherently from
the labels. For fixed $t,w$, we run the left isometry and measure $i$.
Averaging the conditional evaluations over this outcome gives the sum
over the subnormalized vectors $\phi_{tiw}$. The circuit never needs
to divide by the probability of a label.

\paragraph{One challenge location.}
We write $B_d=\sum_j\ket j\otimes B_{dj}$. On a classical challenge
string $z$, the reduction implements the block
\[
                W_z^\dagger B_d B_e^\dagger W_z
\]
with the appropriate identity factors. When $d$ or $e$ is stacked,
the block includes the corresponding coherent header preparation or
its adjoint. Averaging over $z=G_{2n}(s)$ gives the original product,
and averaging over uniform $z$ gives the product of the corresponding
tilde maps. With all other factors fixed, the scalar is linear in this
block. All other public computations, including the preparation of
$\psi_w$, use the actual $G$.

\paragraph{Signed expectations.}
We interfere a product block with the identity on the prepared state.
For a scalar value $z_0$, the test accepts with probability
$(1+\operatorname{Re}z_0)/2$. The overlap with the identity branch
enforces the zero conditions without postselection. Flipping the
output bit reverses the sign of the contribution. We choose with equal
probability between the conditional and unconditional samplers and
assign them opposite signs. This costs a factor of two per signed
header sample. For the products below the procedure runs in polynomial
time without enumerating labels or accessing the challenger coherently.

\subsection{A second moment for the range test}\label{sec:second}

We first bound the effect of conditioning the right header on the
seed when the test records only range success. The quantity we need
is the second moment
\[
          S_0=\E_{t,w}\sum_i\norm{(K_c-K)\phi_{tiw}}^2 .
\]
Expanding the square with two independent signed draws $d,e$ given
$t,w$ yields the operator $D_d^\dagger(D_dD_e^\dagger)D_e$. We apply
the substitution of Section~\ref{sec:blocks} only to the product in
parentheses. Reassembling the square gives
\begin{equation}\label{eq:twirlsquare}
       \E_{t,w}\sum_i
          \norm{\left(\E_d h_{tw}(d)\DT_d^\dagger D_d\right)
                         \phi_{tiw}}^2 .
\end{equation}
The absolute difference from $S_0$ is at most $8\Adv_0$ for an
efficient generator test. The two signed samples contribute a factor
of four and binary interference contributes a factor of two.

To isolate the dependence of the mixed product in
\eqref{eq:twirlsquare} on the right header, we introduce the contraction
\[
     C_d=\sum_j(I_B\otimes V_{dj}^\dagger) B_{dj}
              \ \colon\ U\longrightarrow BUB_0 .
\]
It applies the stack of $B_{dj}$ followed by the adjoint of the stack
of $V_{dj}$ on the label and $E$, leaving $B$ intact. Its norm is at
most one regardless of the number of possible labels. Moving
$V_{dj}^\dagger$ on $E$ past $J^\dagger$ gives
\begin{equation}\label{eq:mixed}
 \DT_d^\dagger D_d=J^\dagger C_d,\qquad
 Z=\DT^\dagger D=J^\dagger C,\qquad C=\E_d C_d .
\end{equation}
Here $J^\dagger$ acts on the returned $SA$ and the register $B$ produced
by $C_d$ or $C$. The averaged identity follows from orthogonality of the
header states in the stack.

Omitting the final contraction $J^\dagger$ in \eqref{eq:twirlsquare}
can only increase the norm. Since $C_d$ and $A_{ti}$ act on disjoint
inputs, they commute. The sum over $i$ then removes the left isometry,
giving the upper bound
\[
       \E_{t,w}\norm{\E_d h_{tw}(d) C_d\psi_w}^2 .
\]
For each fixed $w$, the function $d\mapsto C_d\psi_w$ is independent
of $t$ and has norm at most one. Lemma~\ref{lem:gram} therefore gives
\begin{equation}\label{eq:second}
                       S_0\le\gamma+8\Adv_0 .
\end{equation}
This is where we use the restriction to the range test. Inserting
$T_{w,v(t,i,d,j)}$ before summing over $j$ would in general make the
right map depend on $t,i$.

\subsection{Filtering both sides of the full score}\label{sec:filter}

For the full score, we need products of range maps that preserve the
test's dependence on the returned labels. We obtain them by filtering
the input vector on both sides of the quadratic form.
For an efficiently chosen, polynomially bounded power of two $m$, we
define
\[
 R_m=(I-K)^m,\qquad P_m=I-R_m,\qquad
 g_m[T]=\E_{t,w}\sum_i
       \quadform{P_m\phi_{tiw}}{\mathcal O[T]} .
\]
Both $P_m$ and $R_m$ are positive contractions. On an eigenvector of
$K$ with eigenvalue $x$, the retained amplitude is $1-(1-x)^m$.
To obtain products with common output spaces, we use the expansion
\begin{equation}\label{eq:filter}
       D_dP_m=\sum_{a=0}^{m-1}
          (D_dD^\dagger)(I-DD^\dagger)^a D .
\end{equation}
Indeed, $P_m=\sum_{a=0}^{m-1}K(I-K)^a$ and
$D(I-D^\dagger D)^a=(I-DD^\dagger)^aD$.

We substitute \eqref{eq:filter} and its adjoint into $g_m[T]$. In
each summand we replace the products $D_dD^\dagger$, $DD_d^\dagger$
and every occurrence of $DD^\dagger$ by their tilde versions. The
unpaired $D$ on the right and $D^\dagger$ on the left remain unchanged.
As Table~\ref{tab:types} shows, the products have matching input and
output spaces, whereas $D$ and $\DT$ generally have different domains.
On the ket side we obtain
\begin{equation}\label{eq:filteredmap}
 \begin{aligned}
   \sum_{a=0}^{m-1}(\DT_d\DT^\dagger)
             (I-\DT\DT^\dagger)^a D
       &=\DT_d H_m Z,\\
   H_m&=\sum_{a=0}^{m-1}(I-\KT)^a .
 \end{aligned}
\end{equation}
The equality follows by moving $\DT^\dagger$ through the power and
using \eqref{eq:mixed}. In particular, $\norm{H_m}\le m$. We denote
the resulting signed score by $\gT_m[T]$, so that
\[
 \gT_m[T]=\E_{t,w}\sum_i\E_d h_{tw}(d)\,
       \quadform{\DT_d H_m Z\phi_{tiw}}{T_d}.
\]

\begin{lemma}[Cost of the product substitutions]\label{lem:telescope}
There is an efficient generator test of advantage $\Adv_{m,T}$ with
\begin{equation}\label{eq:telescope}
              |g_m[T]-\gT_m[T]|\le 16m^3\Adv_{m,T}.
\end{equation}
The same bound holds at $T=I$ with its own test.
\end{lemma}

\begin{proof}
Sample the two exponents $a,a'$ independently and uniformly from
$\{0,\ldots,m-1\}$. Order the $a+a'+2$ product occurrences in the
selected term from left to right, padding with zero differences to
$2m$ locations. Pick one location uniformly. Earlier locations have
their substituted form, later ones their original form. Use the challenge
at just the selected product. If it is inside a complement, use the
negative of the product difference since
$(I-M)-(I-M')=-(M-M')$. A padding location returns a fair bit.

Every other factor is a contraction, including the intact complements
implemented in Section~\ref{sec:blocks}. Use the signed $d$ sampler,
the block for $T_d/2$, and binary interference. Each costs a factor
of two. Taking real parts commutes with summation, and the endpoint
scores are real. For each exponent pair the signed differences telescope.
Averaging over the choices gives total factor
$m^2\cdot 2m\cdot 2^3=16m^3$. With $T=I$ one can use the same scaling.
The direct complement blocks avoid the exponential sum of absolute
coefficients that would arise from a binomial expansion.
\end{proof}

\subsection{A shared state distributed before the headers}\label{sec:local}

We now realize the substituted expression by two local instruments.
Fix an \emph{external} seed $w$. The random variable $W=F_t(d)$
will be evaluated on fresh, independent headers and need not equal $w$.
Write
\[
 K_{\mathrm{right}}=\E_d\sum_j V_{dj}^\dagger V_{dj},\qquad
 H_{\mathrm{right}}=\sum_{a=0}^{m-1}(I-K_{\mathrm{right}})^a .
\]
By \eqref{eq:bellmap}, $\KT=I_{AB}\otimes K_{\mathrm{right}}$ and
$H_m=I_{AB}\otimes H_{\mathrm{right}}$. In particular
$H_{\mathrm{right}}/m$ is a contraction on $UB_0$.

\begin{enumerate}
\item Before sampling either header, apply $C$ to the right part of
$\psi_w$. Allocate its output $B$ to the left and $UB_0$ to the right.
Assign the reference and any required purifications to the left.
This gives a fixed shared vector $(I\otimes C)\psi_w$ of norm at most
one. A missing mass may be placed on an abort flag. Equivalently apply
Lemma~\ref{lem:flags} to the normalized vector and multiply by its
squared norm, with the zero vector contributing nothing.
\item Given $t$, the left laboratory applies $A_{ti}$, records $i$,
and applies $J^\dagger$ to the returned $SA$ together with its allocated
$B$. It keeps success, the inner $AB$, the reference and any desired
left work as $Q$.
\item Given $d$, the right laboratory applies $H_{\mathrm{right}}/m$ followed by the
instrument with blocks $V_{dj}$. It reports $j$ on success. Discard
its remaining private output $E$.
\end{enumerate}

This pre-distributed transfer is a choice of the bipartition of a fixed
input vector. The average in $C$ is over an independent right header.
Using $C_d$ for the actual $d$ here would make the shared input depend
on a header and invalidate the local argument. There is no transfer
after either laboratory receives its header.

To verify the factorization, move $C$ past $A_{ti}$ on disjoint
inputs and $H_{\mathrm{right}}$ past $J^\dagger$ on disjoint outputs. The joint
success vector with labels $i,j$ is exactly
\begin{equation}\label{eq:local}
 \bigl(J^\dagger(A_{ti}\otimes I_B)\otimes (V_{dj} H_{\mathrm{right}}/m)\bigr)
     (I\otimes C)\psi_w
       =\frac1m\,\DT_{dj}H_m Z\phi_{tiw}.
\end{equation}
The $B$ in $J^\dagger$ is on the left throughout the local operations.
All registers used by $T_{wv}$ now belong to $Q$, apart from the
classical index $v$ used to select the test. This is why the one-sided
statement of Theorem~\ref{thm:bjk} suffices.

Let $\rho^{(w)}_{WVQ}$ be the joint success state in this experiment.
Use the contraction $\mathcal T_w=\sum_v\ket v\bra v\otimes T_{wv}$
on $VQ$. Select the subnormalized $W=w$ block of \eqref{eq:flags},
denoted $\rho^{(w)}_{W=w,VQ}$. Equation~\eqref{eq:local} gives
\[
 \begin{aligned}
 \gT_m[T]
   &=m^2 L\,\E_w\Tr\!\left[
      \mathcal T_w\left(\rho^{(w)}_{W=w,VQ}
                  -L^{-1}\rho^{(w)}_{VQ}\right)\right].
 \end{aligned}
\]
Indeed selecting this block and multiplying by $L$ produces the weight
$h_{tw}(d)$ after subtracting the actual marginal. The two factors
of $m$ undo the amplitude scaling in \eqref{eq:local}. Trace-norm
duality and Lemma~\ref{lem:telescope} yield
\begin{equation}\label{eq:filteredbound}
 \begin{aligned}
       |\gT_m[T]|&\le m^2 L\delta,\\
       |g_m[T]|&\le B_m[T],\qquad
       B_m[T]=m^2 L\delta+16m^3\Adv_{m,T}.
 \end{aligned}
\end{equation}
Only the statistical term incurs $L$. The computational comparison
has already averaged over $w$. The sum over $i,j$ includes every
return and retains the actual changed seed inside $V$.

\subsection{Removing the filter without a commutation assumption}\label{sec:remove}

It remains to control the mass discarded by the filter under each of
the two header laws. We write $\mathbb A$ for $\E_{t,w}\sum_i$ on
quadratic expressions in $\phi=\phi_{tiw}$, so
$\mathbb A\norm{\phi}^2=1$. For $0\le x\le 1$,
the maximum of $x(1-x)^{2m}$ occurs at $1/(2m+1)$ and is at most
$e_m=1/(2m+1)$. Functional calculus for $K$ gives
\[
              \mathbb A\quadform{R_m\phi}{K}\le e_m .
\]
Under the conditional law, $K_c$ need not commute with the filter.
Writing $\Delta=K_c-K$ and expanding both factors of $R_m=I-P_m$ gives
\[
 \quadform{R_m\phi}{\Delta}
   =\quadform{\phi}{\Delta}
       -2\operatorname{Re}\ip{P_m\phi}{\Delta\phi}
       +\quadform{P_m\phi}{\Delta}.
\]
By Cauchy--Schwarz, the first term and each of the two cross terms
have absolute average at most $\sqrt{S_0}$, since
$\mathbb A\norm{P_m\phi}^2\le 1$. The last term averages to $g_m[I]$.
Consequently
\begin{equation}\label{eq:residual}
 \mathbb A\quadform{R_m\phi}{K_c}
       \le e_m+3\sqrt{S_0}+B_m[I].
\end{equation}

For fixed $d$, we write $u=D_d\phi$, $v=D_dP_m\phi$ and
$r=u-v=D_dR_m\phi$. The difference between the unfiltered and
filtered quadratic forms is
$\ip r{T_du}+\ip v{T_dr}$. Under either law for $d$, both $u$ and
$v$ have average squared norm at most one. Since $\norm{T_d}\le 1$,
the difference under that law is bounded in absolute average by twice
the square root of the average squared norm of $r$. Applying the two
discarded-mass estimates separately and then using
\eqref{eq:filteredbound} gives
\begin{equation}\label{eq:comparison}
 |g[T]|\le B_m[T]+2\sqrt{e_m}
             +2\sqrt{e_m+3\sqrt{S_0}+B_m[I]} .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:comparison}]
The parameter choices imply
$\delta\le 12\cdot 2^{-b}$ and
$\gamma\le 2^{2\ell+1-5b}$. Since $b\ge 8\ell$, for each fixed
polynomial choice of $m$ the statistical costs in \eqref{eq:second}
and \eqref{eq:filteredbound} are negligible. Lemma~\ref{lem:generator}
gives the same conclusion for their computational costs, including
the test with $T=I$.

For each positive integer $c_1$ take $m$ to be the least power of two
at least $\lambda^{2c_1+4}$. By subadditivity of the square root,
the right side of \eqref{eq:comparison} is at most
$4\sqrt{e_m}$ plus terms negligible for this choice of $m$.
Since $4\sqrt{e_m}=O(\lambda^{-c_1-2})$, the gap $|g[T]|$ is eventually
below $\lambda^{-c_1}$. The same gap satisfies this for every $c_1$
because $m$ enters only the proof.

For the remaining gap, a generator test samples both headers
independently, encrypts with its challenge, runs the local channels
and the range test, and reuses the challenge on $\same$. On every
other branch it computes $G(F_i(j))$ publicly. The two challenge laws
give exactly the independent-seed and uniform-stream experiments.
This costs one additional advantage, denoted $\Adv_{\mathrm{str}}$. Even if
the public stream happens to equal the challenge, the reduction follows
the same rule. This proves the theorem.
\end{proof}

We write the right side of \eqref{eq:comparison} as $\varepsilon_m[T]$.
The gap between the real and uniform-stream experiments is thus at
most $\varepsilon_m[T]+\Adv_{\mathrm{str}}$. The generator tests in this
bound may depend on the observer and on $m$. Since
$\varepsilon_m[T]\ge 4/\sqrt{2m+1}$, no single
polynomially bounded choice of $m$ makes this expression negligible.
The simulators we construct next depend only on the strategy and the
public parameters, so we can vary the filter length in the proof while
keeping the simulation gap fixed.

\section{Classical messages in quantum shares}\label{sec:classical}

For classical messages, the uniform-stream experiment reduces the
simulation problem on exact header returns to detecting additive
changes in a Bell label. Individual privacy poses a separate problem.
Even when the Bell marginals are maximally mixed, the coherent control
register on the left can retain information about the label. We use
the same randomness in the label to detect displacements and to bound
the relevant off-diagonal terms.

\subsection{A randomized label with two guarantees}\label{sec:label}

Recall that $a$ is the smallest power of two at least $N$. Put
\[
          k=2a,\qquad q_1=2^a,\qquad n=(k+2)a/2 .
\]
Fix the field $\F_{q_1}$ as in Section~\ref{sec:extractor}. View a
$ka$-bit classical message as $\mu=(\mu_1,\ldots,\mu_k)\in\F_{q_1}^k$.
Draw a uniform field element $u$ and form
\[
 \begin{aligned}
   x_i &= \mu_i+u^{2i+1} \qquad (1\le i\le k),&
   D_0 &=4k+5,\\
   c &=u^{D_0}+\sum_{i=1}^k x_i u^i,&
   z &=(u,x_1,\ldots,x_k,c).
 \end{aligned}
\]
The label has $2n$ bits. The validity check recomputes $c$ from the
other coordinates. Its inverse returns $\mu_i=x_i+u^{2i+1}$.
Binary XOR of labels is field addition in each coordinate.
The tag serves the purpose of algebraic manipulation detection
\cite{CDFPW}. The odd powers in the data coordinates also control
the off-diagonal blocks of a quantum marginal.

\begin{lemma}[Displacements and characters]\label{lem:label}
For any fixed message and any fixed nonzero additive displacement
$\Delta$ of the label,
\begin{equation}\label{eq:amd}
     \Pr_u[z+\Delta\text{ is valid}]
          \le \alpha,\qquad \alpha=(D_0-1)/q_1 .
\end{equation}
For every nonconstant binary character $\chi$ on the label space,
\begin{equation}\label{eq:bias}
        \abs{\E_u\chi(z)}\le\beta,\qquad
        \beta=(D_0-1)/\sqrt{q_1}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\Delta=(h,d_1,\ldots,d_k,e)$. The displaced check succeeds
precisely at the roots of the polynomial
\[
  (u+h)^{D_0}+u^{D_0}+e+
    \sum_{i=1}^k\big((x_i+d_i)(u+h)^i+x_i u^i\big).
\]
If $h\ne 0$, its degree is $D_0-1$ with leading coefficient $h$
because $D_0$ is odd and the terms in the sum have degree at most
$3k+1$. If $h=0$, it reduces to $e+\sum_i d_i u^i$, a nonzero
polynomial of degree at most $k$. For large parameters $D_0<q_1$.
The root count proves \eqref{eq:amd}.

For \eqref{eq:bias}, let $\operatorname{tr}$ be the absolute field
trace to $\F_2$. The trace pairing is nondegenerate, so every such
character is $(-1)^{\operatorname{tr}(P(u))}$ with
\[
 \begin{aligned}
 P(u)={}&b_0u+\sum_{i=1}^k b_i(\mu_i+u^{2i+1})\\
        &+b_{k+1}\left(u^{D_0}+
                \sum_{i=1}^k(\mu_i+u^{2i+1})u^i\right)
 \end{aligned}
\]
for a nonzero coefficient vector over $\F_{q_1}$. A nonzero $b_{k+1}$
gives degree $D_0$. Otherwise the largest selected exponent is one
of $1,3,5,\ldots,2k+1$ and occurs just once. In every case the degree
$d$ is odd. The degree-one sum vanishes by translation. For $d>1$
use the Weil bound for a nontrivial additive character and polynomial
of degree prime to the characteristic \cite[Theorem~5.38]{LN}. The
unnormalized sum has magnitude at most $(d-1)\sqrt{q_1}$. Divide by
$q_1$ to conclude.
\end{proof}

\subsection{Encoding, recovery and length}\label{sec:bell}

On $AB$ write $\Phi=2^{-n/2}\sum_x\ket{x}_A\ket{x}_B$ and
$\Phi_y=(W_y\otimes I)\Phi$. The inner encoder uses $2n$ stream bits
to set $y=z\oplus G_{2n}(w)$ and prepares $\Phi_y$. Apply $J$ and send
the shares of Section~\ref{sec:outer}. After a successful range check
measure $AB$ in the Bell basis, obtaining $y'$. Remove $G_{2n}(F_i(j))$
by XOR and check the resulting label. Return the inverse message on
a valid label, otherwise $\reject$.

Pauli trace orthogonality gives
$\ip{\Phi_y}{\Phi_{y'}}=2^{-n}\Tr(W_y^\dagger W_{y'})=\ind{y=y'}$.
The Bell measurement is implemented by reversing Bell preparation
with the corresponding label convention. With unchanged shares the
range inverse is exact, the two streams agree and the label is valid.
This proves perfect recovery for every choice of coins. The operations
are efficient by field arithmetic, Bell circuits and
Lemma~\ref{lem:generator}. The aggregate rate is
\[
     \frac{ka}{2(n+N+b)}
        =\frac{ka}{(k+2)a+2(N+b)}
        =1-O(1/a)\ \longrightarrow\ 1 ,
\]
since $ka=2a^2$ and $N+b=O(a)$.

\subsection{Privacy with both original headers}\label{sec:everlasting}

Revealing both honest headers fixes the mask on the Bell label. We
therefore analyze the actual generator output for each header pair.
The character bound controls the coherences that remain on the left.

\begin{proposition}\label{prop:privacy}
For every fixed pair of honest headers, the right payload is perfectly
private. The trace distance of the left payload side $SA$ and reference
from a product with the original reference marginal is at most
$L\beta/2$, using a fixed message-independent state on $SA$.
\end{proposition}

\begin{proof}
For fixed $y$ let $P_s=W_{G_{2n}(s)}$ in \eqref{eq:range}. Tracing $S$
removes the cross terms on the right, and each Pauli-conjugated Bell
marginal is $I_B/d_B$. For the left use
$(I\otimes P)\Phi=(P^{\mathsf T}\otimes I)\Phi$. Tracing $B$ in
$J\ket{\Phi_y}\bra{\Phi_y}J^\dagger$ gives the $(s,s')$ block on $A$
\[
        \frac{1}{L d_B}\,
             W_y P_s^{\mathsf T}(P_{s'}^{\mathsf T})^\dagger W_y^\dagger .
\]
Take as comparison state the average left marginal for a uniform
Bell label $y$. If $P_s=P_{s'}$, this block is constant, including
when $s\ne s'$. Otherwise the middle product is a nonidentity Pauli
up to phase. Conjugation by $W_y$ multiplies it by a nonconstant
binary character of $y$. The fixed mask $G_{2n}(F_t(d))$ changes only the
sign of the character on $z$. By \eqref{eq:bias}, averaging over $u$
changes the block from its uniform-label average by trace norm at
most $\beta/L$, since a $d_B$-dimensional unitary has trace norm
$d_B$.

Each matrix unit $\ket s\bra{s'}$ has trace norm one. Summing over
the $L^2$ blocks and dividing by two gives the claimed trace distance.
The comparison retains equal-Pauli coherences and does not require
injectivity of $G$. The bound is negligible because
$L\beta/2=(D_0-1)2^{\ell-a/2-1}$ and $a\ge N\ge 10b\ge80\ell$.

Condition on the classical message. On each such branch the reference
state is untouched, and tensoring with it preserves the bound.
Convexity gives the product comparison with $\rho_R$. Averaging over
the independent original headers while retaining their classical
values, and appending any fixed padding, also preserves the estimate.
Every subsequent operation on the retained systems contracts trace
distance. No computational substitution is used.
\end{proof}

\subsection{An input-independent classical simulator}\label{sec:csim}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to prove simulation. In the uniform-stream experiment,
$y$ is uniform independently of $\mu,u$ and $R$. Sample independent
uniform headers and a uniform $y$ directly. Prepare $J\Phi_y$ with
the specified padding and run the given strategy and the range test.
On success perform the Bell measurement. This procedure up to $y'$
does not need the message or its reference. Use the following rule.
\begin{center}
\begin{tabularx}{0.95\linewidth}{@{}lX@{}}
\toprule
Event & Simulator action\\
\midrule
Range failure & Return $\reject$.\\
Success, $V\ne\same$ & Decode $y'$ with $G_{2n}(V)$ and return the result
as a replacement, including any rejection.\\
Success, $V=\same$, $y'=y$ & Issue the identity instruction.\\
Success, $V=\same$, $y'\ne y$ & Return $\reject$.\\
\bottomrule
\end{tabularx}
\end{center}
On $\same$ the actual unmasked label is $z\oplus(y'\oplus y)$. The
displacement on the last row is nonzero and independent of the field
coin and the message. Condition on the entire sampled transcript through
the Bell measurement. Equation~\eqref{eq:amd} bounds the probability
of a valid displaced label by $\alpha$ for each message. Thus discarding
those passes costs at most $\alpha$ in total trace distance, also with
the reference.

The rule implements \eqref{eq:ideal} with $p$ the probability of the
identity row and $\sigma$ the subnormalized output on the remaining
rows. For each efficient source and observer the real-to-ideal gap is
at most $\varepsilon_m[T]+\Adv_{\mathrm{str}}+\alpha$. For each positive
integer $c$ choose $m$ as in the proof of Theorem~\ref{thm:comparison}
with $c_1=c+1$. The other two terms are negligible by generator security
and \eqref{eq:amd}, so the gap is eventually below $\lambda^{-c}$.
The same simulator works for every $c$, source and observer. Thus its
distinguishing gap is negligible.
Section~\ref{sec:bell} and Proposition~\ref{prop:privacy}
supply the other assertions.
\end{proof}

\section{Quantum messages}\label{sec:quantum}

For quantum messages we keep the same $n$ and both header lengths.
The inner code authenticates the input using encryption and check
qubits in the spirit of \cite{BCGST}. We give the sampling procedure,
error analysis and simulator explicitly. Here the Bell measurement
allows the simulator to sample the weight of the identity operation
on an exact header return that passes the range check.

\subsection{Linear encryption with two check bases}\label{sec:qcode}

Put $p_0=2n$ and $k_0=p_0-2\lambda$. Append $\lambda$ qubits
$\ket{0}$ and $\lambda$ qubits $\ket{+}=(\ket{0}+\ket{1})/\sqrt2$
to the $k_0$-qubit input. Denote this isometric embedding by $P$.
The inner encryption stream is $G_{\lambda^2p_0^2+2p_0}(w)$. Read
the first $\lambda^2$ consecutive $p_0$-by-$p_0$ binary matrices
in a fixed order, choose the first invertible matrix $\mathsf{M}$, and use
$\mathsf{M}=I$ if all fail. The disjoint suffix supplies a Pauli label $z$
on $p_0$ qubits. Define
\[
                 U_{\mathsf{M}}\ket x=\ket{\mathsf{M}x}.
\]
Apply $U_{\mathsf{M}}$ followed by $W_z$, split the encrypted register evenly
into $A,B$ and apply \eqref{eq:range} using $G_{2n}(s)$ on the
independent coherent seed $s$. Use the share layout in
Section~\ref{sec:outer}.

After a successful range test the decoder derives its matrix and
Pauli from $G_{\lambda^2p_0^2+2p_0}(F_i(j))$. Undo the Pauli and then the linear
map. Project the check qubits onto their initial joint state. On
success return the remaining register, otherwise reject. Gaussian
elimination gives polynomial-size circuits for the linear operations
and their inverses. The fallback matrix is invertible too, so every
honest stream gives exact recovery, even on an entangled input.
The rate is
\[
               \frac{p_0-2\lambda}{p_0+2(N+b)}
                     \ \longrightarrow\ 1 .
\]

For a uniform stream, successive columns of a uniform candidate are
independent of their predecessors. The probability the columns form
a basis is
\[
    \prod_{i=1}^{p_0}(1-2^{-i})
      \ge \frac12\left(1-\sum_{i=2}^{p_0}2^{-i}\right)
      \ge \frac14 .
\]
Conditional on finding a basis the selected matrix is uniform on
$\GL(p_0,2)$. The distance from uniform is therefore at most
$\nu=(3/4)^{\lambda^2}$, and the Pauli suffix is exactly uniform
and independent of $\mathsf{M}$.

\subsection{Individual computational privacy}\label{sec:qprivacy}

For a single share, we first compare the seed with a uniform seed
independent of the visible header. On the left this holds exactly.
After we discard the right header, $w$ is uniform given $t$ by
Lemma~\ref{lem:fiber}. On the right, after we discard $t$, replacing
$(w,d)$ by two independent uniform strings costs at most $\sqrt\gamma/2$
in total variation by Lemma~\ref{lem:gram}.

For either share, a generator test can now use its challenge as the
encryption stream, apply the public isometry $J$ and trace out the
unobserved systems. With a uniform stream, averaging over the Pauli
mask leaves the encrypted register in the state $I_{AB}/2^{p_0}$,
independent of $R$, for every choice of $\mathsf{M}$. The isometry and
partial trace preserve this independence. This gives an efficiently
preparable comparison state for each complete share as in
Definition~\ref{def:privacy}. The argument uses one generator
replacement for the share under consideration and applies to
efficient observers.

\subsection{Analysis on the exact-return branch}\label{sec:qerror}

Apply Theorem~\ref{thm:comparison} with the new inner code. In the
uniform-stream experiment, consider the instrument that accepts the
encrypted $p_0$-qubit register as input, samples the two independent
headers, applies $J$, runs the strategy and reads the returned headers
and range outcome. Keep the changed seed when needed. The instrument,
up to and including the range test, is independent of the stream.
On range failure and on changed headers, no subsequent operation
uses the encryption stream. We can average the encryption Pauli before
this instrument on those branches. They give fixed subnormalized
outputs tensored with $\rho_R$.

For range success and $V=\same$, let $L_j$ be Kraus operators of the
corresponding trace-nonincreasing map on the encrypted register.
Here $j$ indexes Kraus operators after summing internal records.
Write $d_0=2^{p_0}$ and expand
\[
    L_j=\sum_v c_{jv}W_v,\qquad
    c_{jv}=d_0^{-1}\Tr(W_v^\dagger L_j),\qquad
    q_v=\sum_j|c_{jv}|^2 .
\]
The conjugation $W_z^\dagger W_v W_z$ is $W_v$ times its binary
symplectic character of $z$. Distinct $v$ have orthogonal characters.
Averaging the encryption Pauli and its decoding inverse therefore
removes all terms with different Pauli indices. More explicitly, set
$\tau=(P\otimes I_R)\rho_{MR}(P^\dagger\otimes I_R)$ and suppress
identities on $R$. After inverting the linear transformation and before
testing the checks, the substate for fixed $\mathsf{M}$ is
\[
       \sum_v q_v\,(U_{\mathsf{M}}^\dagger W_v U_{\mathsf{M}})\,\tau\,
                         (U_{\mathsf{M}}^\dagger W_v^\dagger U_{\mathsf{M}}).
\]
The weights are independent of the input and matrix, and satisfy
\[
      \sum_v q_v
        =\frac{1}{d_0}\sum_j \Tr(L_j^\dagger L_j)\le 1 .
\]
This is the probability of this whole branch on a maximally mixed
payload. The term $v=0$ returns the message and reference exactly.

For $v=(v_X,v_Z)$, evaluation on a basis state shows that
$U_{\mathsf{M}}^\dagger W_v U_{\mathsf{M}}$ has label
$(\mathsf{M}^{-1}v_X,\mathsf{M}^{\mathsf T}v_Z)$.
If $v_X\ne 0$ and $\mathsf{M}$ is uniform invertible, then $\mathsf{M}^{-1}v_X$ is
uniform among nonzero vectors by transitivity. It must vanish in
the $\lambda$ zero-check positions to pass. If $v_X=0$ and $v_Z\ne 0$,
then $\mathsf{M}^{\mathsf T}v_Z$ is uniform nonzero and must vanish in the
$\lambda$ plus-check positions. For either necessary condition the
probability is
\[
             \frac{2^{p_0-\lambda}-1}{2^{p_0}-1}
                   \le 2^{-\lambda}.
\]
The actual matrix law adds at most $\nu$. For each Pauli term the
transformed error factors across the data and check registers. The
checks either pass or fail deterministically for that term, and
tracing out the data on rejection leaves the original reference
marginal. Replacing every nonidentity term by rejection costs at most
$2^{-\lambda}+\nu$ in trace distance, since the weights sum to at
most one.

\subsection{Sampling the identity weight}\label{sec:qsim}

\begin{proof}[Proof of Corollary~\ref{cor:quantum}]
Prepare $\Phi_0=d_0^{-1/2}\sum_x\ket x\ket x$ and feed one half into
the instrument of Section~\ref{sec:qerror}, keeping the other half.
On range failure output $\reject$. On a changed header pair perform
the changed-key decoding, discard the retained half and output the
result. These branches see the correct maximally mixed input.

On $\same$ and range success test the instrument output and the
retained half with the projector onto $\Phi_0$. Issue the identity
instruction on success and reject otherwise. The unconditional
probability of this instruction is
\[
   \sum_j\abs{\bra{\Phi_0}(L_j\otimes I)\ket{\Phi_0}}^2
       =\sum_j\abs{\Tr(L_j)/d_0}^2=q_0 .
\]
Thus a Bell measurement samples exactly the identity weight without
computing a Kraus decomposition. All other outputs form a single
subnormalized state independent of $\rho_{MR}$. The simulator implements
\eqref{eq:ideal} efficiently. For each efficient source and observer
the total gap is at most $\varepsilon_m[T]+\Adv_{\mathrm{str}}+2^{-\lambda}+\nu$.
For each positive integer $c$, use $c_1=c+1$ in the choice of $m$ in
Theorem~\ref{thm:comparison}. The last three terms are negligible,
so the gap is eventually below $\lambda^{-c}$. The simulator and its
gap are independent of $m$, proving negligibility of the gap.
Sections~\ref{sec:qcode} and~\ref{sec:qprivacy} establish recovery
and privacy.
\end{proof}

\section{Limits of the guarantees}\label{sec:limits}

\subsection{Why the header rule matters}\label{sec:cubic}

The comparison in Section~\ref{sec:laws} distinguishes an exact return
of the physical headers from a change that preserves the seed. The
real decoder derives the same stream in both cases. The next example
shows why exact balance and efficient conditional sampling alone do
not suffice for the comparison.

\begin{proposition}[A cubic header and the comparison]\label{prop:cubic}
Let $E=\F_{2^b}$ and obtain the degree-four extension $D/E$ by two
further doublings of the tower in Section~\ref{sec:extractor}. Use its
public $E$-basis of $D$ and the first $\ell$ members of the binary
basis of $E$ as coefficients $\theta$. Write $\inv(0)=0$ and
$\inv(d)=d^{-1}$ for $d\ne0$. For independent uniform headers
$t\in E$, $d\in D$ consider
\[
  c_t=(1,t,t^2,t^3),\qquad F^{\mathrm{cub}}_t(d)=\pi(c_t\inv(d)),
\]
where $\pi$ has components
$\pi_\theta(y)=\Tr_{D/\F_2}(\theta y)$ for the chosen coefficients.
Each seed has $2^{4b-\ell}$ preimages for fixed $t$, with an efficient
exact conditional sampler. There are efficient separate relabelings
that change every header pair while preserving its seed. For a Bell payload
as in Section~\ref{sec:bell} with tag width $a$, the real and
independent-seed laws for this rule have an efficient acceptance gap
at least $1-2^{-a}-\negl(\lambda)$ under Assumption~\ref{ass:lwe}.
\end{proposition}

\begin{proof}
The coefficients remain linearly independent over $\F_2$ in $D$.
Nondegeneracy of the absolute trace pairing on $D$ gives $\pi$ rank
$\ell$. For fixed $t$, the map $d\mapsto c_t\inv(d)$ permutes $D$
since $c_t\ne0$. Every fiber therefore has the stated size. To sample
it, solve $\pi(y)=w$ by binary elimination, add a uniform kernel vector
to a particular solution and return $d=\inv(y/c_t)$. The bases and
all linear maps have descriptions of polynomial size in $b$.

Fix $h\in E\setminus\{0\}$. The $E$-linear map
\[
    T_h(a,b,c,e)=(a,\ b+ha,\ c+h^2a,\ e+hc+h^2b+h^3a)
\]
is triangular with diagonal one and satisfies $T_h c_t=c_{t+h}$.
Let $T_h^*$ be its adjoint for the nondegenerate relative trace
pairing $(y,z)\mapsto\Tr_{D/E}(yz)$. Return
\[
             i=t+h,\qquad
             j=\inv\big((T_h^*)^{-1}\inv(d)\big).
\]
These operations use field arithmetic and linear algebra in dimension
four. Since $T_h$ is $E$-linear, $T_h(\theta c_t)=\theta c_i$.
Moving $T_h$ across the trace pairing gives
\[
        \Tr_{D/E}(\theta c_i\inv(j))
             =\Tr_{D/E}(\theta c_t\inv(d)).
\]
Taking the trace down to $\F_2$ proves equality in every coordinate,
including $d=0$. Nevertheless $i\ne t$ always. This symmetry holds
for any degree-four extension of finite binary fields and any choice
of coefficients in the base field. Independence of the coefficients
was needed for balance.

Leave the payloads intact. Real decoding succeeds with certainty. In
the independent-seed experiment the decoder always uses the public
recomputed stream. The independent encryption stream can be replaced
by uniform with one generator gap. The label reaching the validity
check is then uniform even given the headers. For each prefix
$(u,x_1,\ldots,x_k)$ exactly one of the $2^a$ tags passes. Testing
whether the decoder rejects separates the two laws by the stated amount.
\end{proof}

The distinction between the comparison and the simulation definition
is essential here. The strategy in the proof returns the original
message in the real experiment, exactly as the identity branch of
\eqref{eq:ideal} permits. The proposition rules out this comparison
for the cubic rule alone. The header function in \eqref{eq:header}
combines exact sampling with control of the recomputed seed even when
only the affine argument changes.

\subsection{Access to memories and repeated calls}\label{sec:observer}

Everlasting privacy in Theorem~\ref{thm:main} concerns a retained share.
The proof of decoded-output simulation uses generator security against
efficient tests. For example, any deterministic generator
mapping $\ell$ bits to $r>\ell$ bits has support of size at most
$2^\ell$. Testing membership in that support distinguishes its output
from uniform with gap at least $1-2^{\ell-r}$ given unbounded time.
The stream hybrid therefore cannot by itself justify statistical
simulation for arbitrary final measurements.

There is only one submission and one decoding. No record of successive
acceptances is simulated. Also, allowing the laboratories to pool their
final memories would change the experiment. They could keep their
original shares and submit a fresh encoding of a dummy message prepared
in advance. Pooling the originals permits public recovery. A requirement
of secrecy against that pooled system would contradict correctness.

\subsection{A privacy bound for quantum inputs}\label{sec:converse}

The distinction between statistical and computational privacy also
affects the rate for quantum messages. We consider an arbitrary
two-share code on $s$ qubits, with $s$ tending to infinity, and assume
that the recovery error and both individual privacy errors vanish in
trace distance, including a reference. We take the message to be
maximally entangled with an $s$-qubit reference $R$ and denote the
complete shares by $A_1,A_2$.

For two states at trace distance $\epsilon$, Winter's continuity
bound \cite[Lemma~2]{Winter} limits the change in $S(R\mid C)$ to
\[
     2\epsilon\log|R|+(1+\epsilon)
          h_2\!\left(\frac{\epsilon}{1+\epsilon}\right),
\]
where $h_2$ is binary entropy. By privacy, $S(R\mid A_1)\ge s-o(s)$.
A recovered maximally entangled pair has conditional entropy $-s$, so
continuity and data processing on the conditioning system give
$S(R\mid A_1A_2)\le -s+o(s)$. Therefore
\[
 \begin{aligned}
  2s-o(s)
    &\le I(R:A_2\mid A_1)\\
    &= S(A_2\mid A_1)-S(A_2\mid RA_1)
      \le 2\log|A_2| .
 \end{aligned}
\]
The last inequality follows from subadditivity and the entropy
triangle inequality. Interchanging $A_1,A_2$ gives the same lower
bound on the length of the other share. Under these statistical
hypotheses the aggregate rate is therefore at most $1/2+o(1)$.
Corollary~\ref{cor:quantum} requires only computational privacy.
The classical message space in Theorem~\ref{thm:main} excludes the
maximally entangled input used in this argument.

\section{Error accounting and finite checks}\label{sec:checks}

Table~\ref{tab:costs} collects the bounds in the order in which they
enter the proof. The bound on the conditional discarded mass uses both
the second moment and the filtered identity score. The second moment alone
would leave the quadratic term in $P_m$ uncontrolled. Each row holds
for every admissible $m$. Choosing $m$ separately for each target
exponent proves negligibility of the same simulation gap.

\begin{table}[htbp]
\centering
\caption{Costs for a fixed observer and filter length. The last two
rows are alternatives for the two message spaces.}\label{tab:costs}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Upper bound\\
\midrule
Range second moment $S_0$ & $\gamma+8\Adv_0$\\
Filtered gap $|g_m[T]|$ & $m^2L\delta+16m^3\Adv_{m,T}$\\
Independent discarded mass & $e_m=1/(2m+1)$\\
Conditional discarded mass & $e_m+3\sqrt{S_0}+B_m[I]$\\
Real to independent seed & $\varepsilon_m[T]$ from \eqref{eq:comparison}\\
Independent seed to uniform stream & $\Adv_{\mathrm{str}}$\\
Classical simulation after uniformization & $(4k+4)/2^a$\\
Quantum simulation after uniformization & $2^{-\lambda}+(3/4)^{\lambda^2}$\\
\bottomrule
\end{tabular}
\end{table}

The accompanying program \texttt{verify.py} uses only the Python
standard library. The command to run it from its directory is
\begin{center}
\texttt{python3 -I -B -W error verify.py}
\end{center}
The program uses exact enumeration and rational arithmetic for the
discrete checks and an absolute tolerance of $2\cdot10^{-10}$ for the
main complex matrix comparisons. Failed checks raise exceptions even
when Python assertions are disabled.

For the sampling and extraction steps, the program compares product
intervals with direct grid counts, enumerates the affine fibers with
the zero-slope correction, and tests both conditional marginals with
coherent source copies. It checks the Gram and adjoint inequalities
on exact and perturbed examples. The matrix tests cover rectangular
complements, stacked maps with private work, all eight equality patterns
for $t,x,r$, and noncommuting $K_c,K$. They compute the left residual
in \eqref{eq:local} independently of the substituted score. A nonuniform
Pauli list gives a nonzero difference in the telescoping sum in
\eqref{eq:telescope}.

Further tests cover label validity and bias, repeated Paulis in the
two marginals, the Bell identity weight, binary linear checks,
parameter inequalities and the cubic symmetry. For each of two
messages, the classical simulation test enumerates all $2^{16}$ masks
and all $16$ field coins and compares the resulting decoded distribution
with the ideal one. These finite examples check the identities and
error accounting. They neither instantiate Theorem~\ref{thm:bjk} at
the asymptotic lengths nor establish Assumption~\ref{ass:lwe} or the
asymptotic security claim.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}